\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1in,bottom=1in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The logarithmic query complexity of monotonicity testing on the cube},pdfauthor={Tom Light}}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,d}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\ep}{\varepsilon}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cF}{\mathcal F}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}

\newcommand{\cG}{\mathcal G}

\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\vspace{-2.6em}The logarithmic query complexity of\\ monotonicity testing on the cube}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
We study the number of queries needed to test coordinatewise monotonicity of a Euclidean $1$-Lipschitz function on $[0,1]^d$. For every fixed $1\le p<\infty$ and fixed $L^p$ distance threshold $0<\tau<(\mathbb E|Z|^p)^{1/p}/\sqrt{12}$, where $Z$ is standard normal, we prove a lower bound of $\Omega(\log(2d))$. This matches the adaptive one-sided upper bound using exact function values. The lower bound holds even for linear functions, with arbitrary adaptive linear measurements and two-sided error. We construct two distributions of coefficients by matching moments at geometric scales. To bound the total variation distance between the resulting observation laws, we control both the local change of the density and the probability of observations outside its original support. We also prove bounds for vanishing thresholds. Using a directed gradient inequality from a companion paper, we obtain matching rates for $1\le p<2$ and inverse thresholds up to $\exp(Ad)$ for each fixed $A>0$.
\end{abstract}

\section{The testing problem}
Let $d$ be a positive integer and let $Q=[0,1]^d$ have Lebesgue measure. Write $x\preceq y$ if $x_i\le y_i$ for every $i$. We use $v\cdot w=\sum_i v_iw_i$ and $|v|=(v\cdot v)^{1/2}$. For $1\le p<\infty$ set
\[
 \|h\|_{L^p(Q)}=\left(\int_Q|h(x)|^p\dd x\right)^{1/p},\qquad
 d_p(f)=\inf_{g\in\cM_p}\|f-g\|_{L^p(Q)},
\]
where $\cM_p$ consists of elements of $L^p(Q)=\{h:\|h\|_{L^p(Q)}<\infty\}$ with a representative satisfying $g(x)\le g(y)$ for every $x\preceq y$. As usual we identify measurable functions equal almost everywhere in this space.

We use the testing model of \cite[Definition 1.3 and the discussion following it]{P24}. The input $f:Q\to\R$ satisfies $|f(x)-f(y)|\le M|x-y|$ with $M>0$. A tester accepts each monotone input with probability at least $2/3$ and rejects each input with $d_p(f)\ge\ep>0$ with probability at least $2/3$. In between, either answer is allowed. We normalize to $M=1$ since $d_p(f/M)=d_p(f)/M$, and write $\tau=\ep/M$ for the normalized threshold. We call an input with $d_p(f)\ge\tau$ after normalization \emph{far}.

One query asks for a single exact value $f(x)$ or a scalar $v\cdot\nabla f(x)$ for $x\in Q$ and $v\in\R^d$. The latter answer is $\bot$ if no vector $\nabla f(x)$ satisfies
\[
 \lim_{\substack{h\to0,\ h\ne0\\ x+h\in Q}}
 \frac{f(x+h)-f(x)-\nabla f(x)\cdot h}{|h|}=0 .
\]
Every lower bound below uses functions smooth on a neighborhood of $Q$. Queries and the decision can depend measurably on past answers and independent random coins. Let $\cQ_p(d,\tau)$ be the smallest integer $q$ for which such a tester uses at most $q$ queries in the worst case. One-sided error means that a monotone input is accepted with probability one.

\begin{thm}\label{main}
Let $Z$ have density $(2\pi)^{-1/2}\exp(-z^2/2)$ on $\R$ and put
\[
 c_p=(\E|Z|^p)^{1/p}/\sqrt{12}.
\]
For fixed $1\le p<\infty$ and fixed $0<\tau<c_p$, as $d\to\infty$,
\begin{equation}\label{log}
                  \cQ_p(d,\tau)=\Theta_{p,\tau}(\log(2d)).
\end{equation}
The lower bound holds for linear functions and arbitrary exact linear measurements of their coefficient vector. The upper bound uses only values and has one-sided error.
\end{thm}

In particular, $c_1=1/\sqrt{6\pi}$, $c_2=1/\sqrt{12}$ and $c_p\ge c_1$. Thus $\tau=1/8$ works simultaneously for all fixed $p$. We make no assertion that $c_p$ is a transition point. 

The notation $A=O_b(B)$ or $A\lesssim_b B$ denotes $A\le C_b B$ for a finite positive constant depending only on $b$. We write $A\gtrsim_b B$ or $A=\Omega_b(B)$ for the reverse comparison, and $A\asymp_b B$ or $A=\Theta_b(B)$ for both. Logs are natural unless a base is indicated.

Ferreira Pinto Jr.\ \cite{P23,P24} studied the continuous problem. The $L^2$ directional derivative tester in \cite[Theorem 3.2]{P24} uses $O(\sqrt d\,\tau^{-2}\log(2d))$ queries for $0<\tau\le1$. The lower bound of \cite[Definition 4.1 and Theorem 4.2]{P24} concerns derivative-pair testers, which are restricted in how they use the answers. Problem 8.1 of \cite{Thesis} asks for a polynomial dimension lower bound for general testing. The adaptive upper bound of \cite[Theorem 3]{Light} is $O_p(R^{\max(2,p)}\log(2d))$ for $R=1/\tau\ge1$. It excludes such a polynomial lower bound at fixed threshold, also for $\tau>1$ by testing at threshold one. Theorem~\ref{main} gives the matching lower bound. For completeness Section~\ref{upper} supplies the argument for the upper bound in \eqref{log}, independently of the diffusion estimates in \cite{Light}. We do not determine the optimal nonadaptive complexity. For the linear subclass, \eqref{linrate} also gives the joint dependence on dimension and threshold.

\paragraph{The difficulty with adaptive measurements.}
For $f_w(x)=w\cdot x$ a value can involve all $d$ coefficients. In fact a single measurement identifies a vector from any known finite set $F\subset\R^d$. It suffices to choose its direction outside $\bigcup_{w\ne w'\in F}\{v:v\cdot(w-w')=0\}$. We therefore use continuous positive noise and superimpose perturbations with the same first two moments under both hypotheses at each of $L$ geometric scales. The task is to decide whether $w$ has significant negative entries, a different goal from the reconstruction problem in \cite{PW}.

Here is the proof structure. For noise translated by $z$, Lemma~\ref{budget} bounds the expected squared norm of the logarithmic gradient $\nabla_z\log p_z(Y)$ of the history density $p_z$. Lemma~\ref{max} uses these derivatives to control rare observations including histories with $p_z(y)=0$ and $p_{z+ae_i}(y)>0$. Lemma~\ref{taylor} bounds the error in a second-order expansion at the remaining observations. Proposition~\ref{replacement} sums the two estimates over all scales and coordinates, giving a total variation bound of order $\lambda q/L$ for $q$ adaptive measurements with total scale weight $\lambda=\sum_j w_j a_j^2$ as in \eqref{replace}. Proposition~\ref{affine} then realizes the two testing promises.

\paragraph{Two parameters.}
Write $R=1/\tau$. All bounds below concern sufficiently large $d$. Upper bounds are for one-sided adaptive value queries. Lower bounds allow both oracles and two-sided error.

\begin{thm}\label{joint}
Fix $1\le p<\infty$ and $0<\tau_0<c_p$. For $0<\tau\le\tau_0$,
\begin{equation}\label{lb}
 \cQ_p(d,1/R)\ \gtrsim_{p,\tau_0}\
 \begin{cases}
 R^2(1+\log(\sqrt d/R)), & R\le\sqrt d,\\
 d(R/\sqrt d)^{pd/(d+p)},& R\ge\sqrt d.
 \end{cases}
\end{equation}
Moreover $\cQ_p(d,1/R)\lesssim R^2\log(2d)$ for $1\le p\le2$, so for $p=2$ the first lower bound matches up to constants depending on $\delta,\tau_0$ if $R\le d^{1/2-\delta}$ for fixed $0<\delta<1/2$.
\end{thm}

\begin{cor}\label{jointcor}
Fix $1\le p<2$ and $0<\tau_0<c_p$. Assume the directed gradient estimate \eqref{directed} from \cite[Theorem 1 and Proposition 12]{Light}. Then, for any fixed $A>0$ and $1/\tau_0\le R\le\exp(Ad)$,
\begin{equation}\label{jrate}
 \cQ_p(d,1/R)\ \asymp_{p,\tau_0,A}\
 \begin{cases}
 R^2(1+\log(\sqrt d/R)), & R\le\sqrt d,\\
 d(R/\sqrt d)^p,&R\ge\sqrt d .
 \end{cases}
\end{equation}
\end{cor}
For $p=1$ the second line is $\sqrt d\,R$. The two expressions in \eqref{jrate} agree at $R=\sqrt d$. For larger $R$ the ratio between the two expressions $d(R/\sqrt d)^p$ and $d(R/\sqrt d)^{pd/(d+p)}$ is $(R/\sqrt d)^{p^2/(d+p)}$. We leave the uniform two-parameter problem beyond the indicated ranges open. These bounds also apply to the infimum over testers of the worst-case expected number of queries, as explained at the end of Section~\ref{small}.

\section{Information in exact adaptive measurements}\label{info}
We use $I_n$ for the $n$ by $n$ identity matrix and $U^\top$ for the transpose of $U$. We write $\PP$ for probability, $\E T=\int T\dd\PP$ for expectation, $\one_E$ for the indicator of $E$ and $a^\pm=\max(\pm a,0)$. The vector $e_i$ has entry one at $i$ and zero elsewhere. We first fix the random coins. In ambient dimension $D\ge1$, a deterministic measurement strategy observes a history $Y=(Y_1,\ldots,Y_q)$ for $X\in\R^D$, with
\[
 Y_j=u_j(Y_{<j})\cdot X,\qquad Y_{<j}=(Y_1,\ldots,Y_{j-1}).
\]
Every row is a Borel function of the preceding answers. Once the coins are fixed, exactly the same functions are used under the two hypotheses.

For $q\le D$ one can give the strategy orthonormal rows without losing any answers. If a requested row is $a$, write $r=a-\sum_{\ell<j}(a\cdot u_\ell)u_\ell$. For $r\ne0$ ask for $Y_j$ with $u_j=r/|r|$ and recover
\[
 a\cdot X=\sum_{\ell<j}(a\cdot u_\ell)Y_\ell+|r|Y_j .
\]
If $r=0$, the answer is known. Fill this slot and any unused slots after stopping by applying this orthogonalization to the first coordinate vector with nonzero remainder. This is measurable and the original history and decision are functions of the enlarged history. Throughout Sections~\ref{info} and \ref{many}, density statements refer to this orthonormal history with $1\le q\le D$. With no measurements the history is constant.

Let $X=z+G$ where $z$ is deterministic and $G$ has independent coordinates with one of the following two densities, the same for all coordinates. Fix $k=16$ and put
\begin{equation}\label{dens}
 h(x)=\frac{x^k\ee^{-x}}{k!}\one_{\{x>0\}}
 \quad\text{or}\quad
 h(x)=\frac{(1-x^2)^k\one_{\{|x|<1\}}}{\int_{-1}^1(1-t^2)^k\dd t}.
\end{equation}
We denote the product density by $h_D(g)=\prod_i h(g_i)$. Write $\PP_z,\E_z$ for probability and expectation at center $z$. Denote the density of $(Y_1,\ldots,Y_j)$ by $p_z^{(j)}$, with $p_z^{(0)}=1$ and $p_z=p_z^{(q)}$.

\paragraph{Density along a fixed history.}
For fixed $y\in\R^q$, let $U=U(y)$ have rows $u_j(y_{<j})$. Thus $UU^\top=I_q$, $P=U^\top U=P^\top=P^2$ projects onto the row space, and $\ker U=\{w:Uw=0\}$. With Euclidean volume on this kernel we have
\begin{equation}\label{fiber}
        p_z(y)=\int_{\ker U} h_D(U^\top y+w-z)\dd w .
\end{equation}
For a zero-dimensional kernel the integral is evaluation at $w=0$. For a prefix use its rows and answers only. To prove the formula, let $U_{<j}$ have the previous rows and $K=\ker U_{<j}$. Once the prefix is fixed, every point of the old slice has the form
\[
 x=U_{<j}^\top y_{<j}+t u_j+w',\qquad
 t\in\R,\qquad w'\in K\cap\{w:w\cdot u_j=0\}.
\]
Since $u_j\in K$ has length one, the new answer is $t$ and the volume element on the slice is $\dd t\dd w'$. Iterating this orthogonal decomposition by Fubini's theorem gives \eqref{fiber}. The bases can be chosen measurably by the coordinate rule above. In particular, for every fixed prefix $u$,
\begin{equation}\label{prefix}
 \int_{\R}p_z^{(j)}(u,t)\dd t=p_z^{(j-1)}(u).
\end{equation}
Inserting a bounded measurable function $\phi(G)$ in the same calculation gives the following version of conditional expectation at $p_z(y)>0$, also valid by truncation for integrable $\phi$ whenever the integral is finite:
\begin{equation}\label{disintegrate}
 \E_y\phi(G):=\E_z[\phi(G)\mid Y=y]
 =\frac{\int_{\ker U}(\phi h_D)(U^\top y+w-z)\dd w}{p_z(y)} .
\end{equation}
The subscript $y$ leaves the current center $z$ implicit.

With $y$ frozen, $p_z(y)$ is log-concave in $z$, meaning
$p_{(1-t)z+tz'}(y)\ge p_z(y)^{1-t}p_{z'}(y)^t$ for $0<t<1$. Indeed the integrand is log-concave jointly in $(w,z)$, so apply Pr\'ekopa's marginal theorem \cite[Theorem 3.3]{SW}. One may first restrict $z$ to any closed ball to make the joint integral finite. For a fixed prefix $u$ the next row is fixed as well. Thus $p_z^{(j)}(u,t)$ is jointly log-concave in $(z,t)$ and remains log-concave in $z$ after integration over any fixed interval in $t$.

The extended densities in \eqref{dens} have three continuous derivatives vanishing at the endpoints of their supports. For the first law the product density and its first three derivatives at $g$ are bounded in absolute value by $C_D(1+|g|)^{kD}\exp(-|g|)$, since on the positive orthant $\sum g_i\ge |g|$. The second law has compact support. On bounded sets of centers these give integrable majorants on each fixed slice, also when including the next scalar variable in the integration. Hence center derivatives through order three pass inside the integrals. For a fixed prefix both next-answer densities are continuous in $t$ by the same bounds. We never differentiate a row as a function of earlier answers.

\subsection{A bound on the sum of squared scores}
On the interior of the support let $s_i=-(\log h)'(G_i)$ and $H_i=-(\log h)''(G_i)$, and put $H=\diag(H_1,\ldots,H_D)$. For the two densities, respectively,
\[
 (s_i,H_i)=\left(1-\frac{k}{G_i},\frac{k}{G_i^2}\right)
 \quad\text{or}\quad
 \left(\frac{2kG_i}{1-G_i^2},\frac{2k(1+G_i^2)}{(1-G_i^2)^2}\right).
\]
For the first law, $H_i=(1-s_i)^2/k$. For the second law,
\[
 (1-G_i^2)^2\big(4k+(2/k)s_i^2-H_i\big)
 =2k(1-G_i^2+2G_i^4)\ge0 .
\]
Thus $0\le H_i\le4k+(2/k)s_i^2$. All terms are integrable. Integration of $h'=-s_i h$ and $h''=(s_i^2-H_i)h$ in the scalar argument gives $\E s_i=0$ and $\E s_i^2=\E H_i$.

Define the score and the negative Hessian of the log density, at $p_z(y)>0$, by
\begin{equation}\label{score}
 S=\nabla_z\log p_z(y)=\E_z[s\mid Y=y],\qquad
 J=-\nabla_z^2\log p_z(y)=\E_z[H\mid Y=y]-\Cov_z(s\mid Y=y).
\end{equation}
Here $s=(s_i)_{i=1}^D$ and $\Cov_y(s)=\E_y[(s-\E_y s)(s-\E_y s)^\top]$. In fact the two derivatives of the integrand in \eqref{fiber} give
\[
 \frac{\nabla_z p_z(y)}{p_z(y)}=\E_y s,\qquad
 \frac{\nabla_z^2 p_z(y)}{p_z(y)}=\E_y[ss^\top-H].
\]
The identities hold on the positive slice, and the first two derivatives vanish where the product density is zero. Taking logarithmic derivatives proves \eqref{score}. Translating $w$ by $(I_D-P)z\in\ker U$ shows that $p_z(y)$ depends only on $Pz$, so $PS=S$ and $J=PJP$. Log-concavity gives $v^\top Jv\ge0$ for all $v\in\R^D$.

\begin{lem}\label{budget}
There is an absolute constant $C$ such that for either density, any orthonormal strategy and any $z$,
\begin{equation}\label{budgeteq}
                         \E_z |S|^2\le C q .
\end{equation}
\end{lem}
\begin{proof}
Since $J_{ii}\ge0$, $\Var_y(s_i):=\E_y[(s_i-S_i)^2]\le\E_y H_i$. Combining this inequality with $H_i\le4k+(2/k)s_i^2$ and solving for $\E_y H_i$ gives
\[
 \E_y s_i^2\le S_i^2+\E_y H_i,\qquad
 \E_y H_i\le C_0+\lambda S_i^2,\qquad
 C_0=\frac{4k}{1-2/k},\quad \lambda=\frac2{k-2}<1.
\]
For the trace $\tr J=\sum_i J_{ii}$, taking expectations in \eqref{score} and using $\E s_i^2=\E H_i$ gives $\E_z\tr J=\sum_i(\E H_i-\E s_i^2+\E_z S_i^2)=\E_z|S|^2$. On every fiber, the covariance matrix in \eqref{score} is positive semidefinite. Therefore
\[
 \tr J=\tr(PJP)\le\sum_i P_{ii}\E_y H_i
 \le C_0 q+\lambda |S|^2
\]
since $\tr(P(\E_y H)P)=\sum_iP_{ii}\E_y H_i$, $\sum_iP_{ii}=q$ and $0\le P_{ii}\le1$. Taking expectations and dividing by $1-\lambda=6/7$ proves \eqref{budgeteq}. This argument includes the dependence between $P$ and the answers $Y$.
\end{proof}

\subsection{Large likelihood ratios and moving supports}\label{support}
An additive shift may produce observations that were impossible at the original center. We bound their probability together with that of other exceptional observations. The binary subdivisions below are auxiliary events on the exact history. The strategy still sees every answer in full.

\begin{lem}\label{max}
For either density in \eqref{dens} there are nonnegative measurable functions $M_i=M_i(z,Y)$ independent of the choice of shift $a$ and threshold $\eta$. At each $z$ they satisfy
\begin{equation}\label{doob}
      M_i\ge |S_i|,\qquad \sum_i\E_z M_i^2\le 4\E_z|S|^2 ,
\end{equation}
where the first inequality holds $\PP_z$-almost surely. For every Borel set $B\subseteq\R^q$, $1\le i\le D$, $a\ne0$ and $\eta>0$,
\begin{equation}\label{tail}
 \PP_{z+ae_i}(B)
 \le \ee^\eta\PP_z(B)+2\ee^\eta\,\PP_z\{M_i\ge\eta/|a|\}.
\end{equation}
\end{lem}
\begin{proof}
\emph{Step 1. Subdivide one answer at a time.}
Fix the reference center $z$. At step $j$ and prefix $u$ with $p_z^{(j-1)}(u)>0$, write
\[
 f_u(t)=\frac{p_z^{(j)}(u,t)}{p_z^{(j-1)}(u)},\qquad
 F_u(t)=\int_{-\infty}^t f_u(s)\dd s,\qquad
 J_u=\{t:f_u(t)>0\}.
\]
By \eqref{prefix}, continuity and log-concavity, $f_u$ is a probability density and $J_u$ is a nonempty open interval, possibly unbounded. At depth $n\ge0$ use the intervals
\[
 I_{n,l}(u)=(t_{n,l-1},t_{n,l}]\cap\R,\qquad 1\le l\le 2^n,
\]
where $t_{n,0}=-\infty$, $t_{n,2^n}=\infty$ and the interior cuts are $t_{n,l}=\inf\{r\in\mathbb Q:F_u(r)\ge l2^{-n}\}$. The cuts are measurable in $(z,u)$, every interval has conditional mass $2^{-n}$ and its two children divide that mass equally. At a reference-null prefix use any fixed nested dyadic partition, for instance the same rule with the standard normal density.

Let $L_{j,n}$ be the interval index containing $Y_j$ for prefix $Y_{<j}$ and define
\[
 \cF_{j,n}=\sigma(Y_{<j},L_{j,n}),\qquad
 \cF_{j,\infty}=\sigma(Y_1,\ldots,Y_j),\qquad
 M_i=\sup_{j,n}|\E_z[s_i\mid\cF_{j,n}]| ,
\]
where $1\le j\le q$ and $n\in\{0,1,\ldots\}\cup\{\infty\}$. Use \eqref{disintegrate} at exact prefixes and the integral formula in Step 2 at finite depths, with zero for a zero denominator. These are jointly measurable versions. The fields are totally ordered by inclusion and all lie in $\sigma(Y)$. Thus $\E_z[s_i\mid\cF]=\E_z[S_i\mid\cF]$ for each such field $\cF$, and the last field gives $M_i\ge |S_i|$ almost surely.

For any finite subfamily including the last field, let $W$ denote the corresponding maximum. Remove duplicate fields from the finite family. For $t>0$ put $m_{\cF}=\E_z[S_i\mid\cF]$ and
\[
 A_{\cF}=\{|m_{\cF}|\ge t\}\cap
 \bigcap_{\cG\subsetneq\cF}\{|m_{\cG}|<t\},
\]
where the intersection is over earlier fields of this family. These events are disjoint, belong to their respective fields and cover $\{W\ge t\}$. Thus
\[
 t\PP_z(W\ge t)\le\sum_{\cF}\E_z[\one_{A_{\cF}}|S_i|]
   =\E_z[\one_{\{W\ge t\}}|S_i|].
\]
Integrating in $t$ yields $\E_z W^2\le2\E_z[W|S_i|]\le2(\E_z W^2\,\E_z S_i^2)^{1/2}$. Exhaust the countable family by increasing finite subfamilies, use monotone convergence and sum over $i$. This proves \eqref{doob}.

\emph{Step 2. Bound the first large ratio.}
Fix $a\ne0$ and put $z'=z+ae_i$. Given a positive reference prefix $u$ and an interval $I=I_{n,l}(u)$, define
\[
 A_I(w)=\int_I p_w^{(j)}(u,t)\dd t,\qquad
 r_I=\frac{A_I(z')}{A_I(z)},\qquad A_I(z)=2^{-n}p_z^{(j-1)}(u).
\]
The ratio uses the \emph{joint} density of the prefix and the indicated event. With $u$ and the cuts held fixed, the calculation in \eqref{score} gives
\[
 \left.\partial_{w_i}\log A_I(w)\right|_{w=z}
 =\E_z[s_i\mid Y_{<j}=u,\ Y_j\in I]=:m_i(u,I).
\]
Indeed inserting $s_i$ into the integral in \eqref{fiber} and integrating over $I$ gives the numerator of the conditional expectation. Log-concavity of $A_I$ gives
\begin{equation}\label{ratio}
 r_I\le\exp\{a\,m_i(u,I)\}.
\end{equation}
This includes $A_I(z')=0$. If $I'$ is a child of $I$ then $r_{I'}\le 2r_I$, since $A_{I'}(z)=A_I(z)/2$ and $A_{I'}(z')\le A_I(z')$.

Put $K=\ee^\eta$. Start with the empty prefix, whose ratio is one. At a surviving prefix with ratio at most $K$, the depth-zero ratio equals the prefix ratio by \eqref{prefix}. Stop at the first interval along the nested sequence with $r_I>K$. Such intervals satisfy $K<r_I\le2K$ and $|m_i(u,I)|>\eta/|a|$ by \eqref{ratio}.

\emph{Step 3. Pass to an exact answer and account for both tails.}
At any $t\in J_u$, the nested intervals containing $t$ shrink to $t$. Indeed each sufficiently small left and right neighborhood has strictly positive reference mass whereas the interval masses tend to zero. By continuity, on a branch without a stop,
\[
 \frac{p_{z'}^{(j)}(u,t)}{p_z^{(j)}(u,t)}
 =\lim_{n\to\infty} r_{I_{n,l(n)}(u)}\le K,
 \qquad t\in I_{n,l(n)}(u).
\]
The endpoints of $J_u$ have zero mass under both densities. For either exterior half-line $H$ of $J_u$, let $b=\int_H p_{z'}^{(j)}(u,t)\dd t$. If $b>0$ the extreme interval containing $H$ has ratio at least $2^n b/p_z^{(j-1)}(u)$ at depth $n$. Thus every branch in $H$ has already stopped at some finite depth. If $b=0$ the half-line contributes no shifted mass.

Continue to answer $j+1$ only on the surviving interior. By induction, up to null sets for both laws, each surviving prefix has positive reference density and ratio at most $K$. For a formal induction, integrate the preceding statements in $u$ over the measurable set of surviving prefixes. Discarded null prefixes have null extensions by \eqref{prefix}. The preceding survival condition depends only on $u$, so the first-stop events at step $j$ are cylinders with prefix $u$ and next answer in an entire first-stop interval.

Let $C$ be the union of these disjoint first-stop events over all steps and depths. Integrating $A_I(z')\le2K A_I(z)$ over the corresponding prefixes and summing gives
\[
 \PP_{z'}(C)\le2K\PP_z(C)\le2K\PP_z\{M_i\ge\eta/|a|\}.
\]
On surviving histories the density ratio is at most $K$, so $\PP_{z'}(B\setminus C)\le K\PP_z(B)$. Adding the last two bounds proves \eqref{tail}.
\end{proof}

\section{Comparing perturbations on many scales}\label{many}
We now use the first density in \eqref{dens}. The score estimate controls the total cost of large shifts. For small shifts we next justify a Taylor expansion whose range of validity depends on the observed history. All estimates in this section are uniform in $D,q,z$ and the strategy.

\subsection{Third derivatives on a fiber}
For $p_z(y)>0$, define $v=Pe_i$ for a fixed coordinate $i$, and define $B_i\ge0$ and $b_i$ by
\begin{equation}\label{local}
 B_i^2=\sum_j v_j^2(1-S_j)^2,\qquad b_i=|S_i|+B_i .
\end{equation}
Since $\sum_i P_{ji}^2=P_{jj}$ and $(1-S_j)^2\le2+2S_j^2$, Lemma~\ref{budget} gives
\begin{equation}\label{bloc}
       \sum_i \E_z b_i^2\le 2\E_z|S|^2+
       2\E_z\sum_j P_{jj}(1-S_j)^2\le Cq .
\end{equation}

\begin{lem}\label{taylor}
There are absolute constants $0<c<1$ and $C>0$ such that for every $z,i$ and $y$ with $p_z(y)>0$, if $a\in\R$ and $|a|b_i\le c$, then
\begin{equation}\label{taylorbound}
 \abs{\frac{p_{z+ae_i}(y)}{p_z(y)}
 -1-aS_i-\frac{a^2}{2}(S_i^2-J_{ii})}\le C |a|^3 b_i^3 .
\end{equation}
\end{lem}

\begin{proof}
\emph{Step 1. Inverse moments under conditioning.}
For each coordinate $j$ and integer $0\le r\le8$ we claim
\begin{equation}\label{inverse}
 \E_y G_j^{-r}\le C_k(\E_y G_j^{-1})^r,\qquad
                k\E_y G_j^{-1}=1-S_j .
\end{equation}
The identity follows from $s_j=1-k/G_j$. For the inequality put $m_l=\E_y G_j^{-l}$ for $0\le l\le8$. These numbers are finite and positive. Indeed the power at zero in the $j$th density is at least $k-8=8$ after reweighting and we retain exponential decay on the slice. For $0\le l\le6$ set
\[
 \E_l T=\frac{\E_y[T G_j^{-l}]}{m_l},\qquad
 h_{j,l}(x)=\frac{x^{k-l}\ee^{-x}}{(k-l)!}\one_{\{x>0\}} .
\]
By \eqref{disintegrate}, $\E_l$ is precisely the expectation on this same fiber after replacing the $j$th density alone by $h_{j,l}$. The proof of \eqref{score} applies to this product because $k-l\ge10$ and each factor is log-concave. Its $j$th score and curvature are $1-(k-l)/G_j$ and $(k-l)/G_j^2$. The nonnegative $j$th diagonal of the new negative log Hessian therefore gives
\[
 (k-l)^2\Var_l(G_j^{-1})\le(k-l)\E_l G_j^{-2}.
\]
Substituting $\E_l G_j^{-r}=m_{l+r}/m_l$ for $r=1,2$ and rearranging gives
\[
 \frac{m_{l+2}}{m_{l+1}}\le
 \frac{k-l}{k-l-1}\frac{m_{l+1}}{m_l}.
\]
Iteration gives $m_{l+1}/m_l\le k m_1/(k-l)$ for $0\le l\le7$. Multiplication proves \eqref{inverse}.

\emph{Step 2. A third derivative bound at the current center.}
Let $F(t)=p_{z+te_i}(y)$. Since $e_i-v\in\ker U$, translating along the fiber replaces $te_i$ by $tv$. If $v=0$, $F$ is constant, $S_i=J_{ii}=B_i=0$, and \eqref{taylorbound} follows. Otherwise $B_i>0$ by \eqref{inverse}. Put
\[
 T=\sum_j v_j(1-k/G_j),\qquad V=k\sum_j v_j^2/G_j^2,\qquad
 W=-2k\sum_j v_j^3/G_j^3 .
\]
These are the first, the negative second, and the third derivatives at zero of $\log h_D(G-tv)$. Since $PS=S$, $\E_y T=v\cdot S=S_i$. Also $|W|\le2V^{3/2}/\sqrt k$, and the triangle inequality and \eqref{inverse} give
\[
 (\E_y V^4)^{1/4}\le k\sum_j v_j^2(\E_y G_j^{-8})^{1/4}
 \le C\sum_j v_j^2(1-S_j)^2=C B_i^2.
\]
Differentiating the density itself, using the justification following \eqref{disintegrate}, yields
\begin{equation}\label{third}
 F'''(0)/F(0)=\E_y[T^3-3TV+W].
\end{equation}

To control $T-S_i$, fix $r\ge1$ and take $t=\pm1/(2r B_i)$. On $V\le r^2 B_i^2$ we have $|tv_j/G_j|\le1/(2\sqrt k)\le1/2$. Thus $\log(1-u)\ge-u-2u^2$ for $|u|\le1/2$, applied coordinatewise, gives
\[
 R_t(G):=\frac{h_D(G-tv)}{h_D(G)}
 \ge\exp\{tT-2t^2 V\}
 \qquad\text{on }\{V\le r^2B_i^2\}.
\]
The conditional law gives full mass to $h_D(G)>0$. Writing $g(w)=U^\top y+w-z$ in \eqref{disintegrate} gives
\begin{equation}\label{supportmean}
 \E_y R_t(G)=
 \frac{\int_{\ker U}\one_{\{h_D(g(w))>0\}}h_D(g(w)-tv)\dd w}{F(0)}
 \le \frac{F(t)}{F(0)}\le \ee^{t S_i}.
\end{equation}
Dropping the indicator can add mass. The last inequality is the tangent bound for the log-concave function $F$.

Let $\PP_y(E)=\E_y\one_E$. On the event $V\le r^2 B_i^2$ and $\pm(T-S_i)>r^2 B_i$, choose the corresponding sign of $t$. Then $R_t\ee^{-t S_i}\ge\exp(r/2-1/2)$. Applying \eqref{supportmean} for the two signs and the fourth moment bound for $V$ gives
\[
 \PP_y\{|T-S_i|>r^2 B_i\}
 \le\PP_y\{V>r^2 B_i^2\}+2\ee^{1/2-r/2}
 \le C r^{-8}+2\ee^{1/2-r/2}.
\]
The substitution $u=r^2B_i$ in $\int_0^\infty3u^2\PP_y(|T-S_i|>u)\dd u$ gives
\[
 \E_y|T-S_i|^3\le B_i^3
 \left(1+\int_1^\infty6r^5(Cr^{-8}+2\ee^{1/2-r/2})\dd r\right)
 \le C' B_i^3 .
\]
Consequently $\E_y|T|^3\le C b_i^3$ and $\E_y V^{3/2}\le C B_i^3$. By H\"older's inequality $\E_y|TV|\le(\E_y|T|^3)^{1/3}(\E_y V^{3/2})^{2/3}\le C b_i^3$. Equation \eqref{third} now yields $|F'''(0)|\le C F(0)b_i^3$.

\emph{Step 3. Keep the entire Taylor segment inside the positive interval.}
On the open interval $\{t:F(t)>0\}$ containing zero, evaluate $S,J,B_i,b_i$ at $z+te_i$. The row space is fixed throughout. Suppress the argument $t$ temporarily. By \eqref{score}, $J=PJP$ and \eqref{inverse},
\[
 0\le J_{ii}=v^\top Jv\le\E_y V\le C B_i^2,\qquad
 0\le J_{jj}\le k\E_y G_j^{-2}\le C(1-S_j)^2.
\]
The bound $J_{ji}^2\le J_{jj}J_{ii}$ for a positive semidefinite matrix gives
\[
 |S_j'|=|J_{ji}|\le C|1-S_j|B_i,\qquad
 |B_i B_i'|\le\sum_j v_j^2 |1-S_j|\,|S_j'|\le C B_i^3.
\]
In particular $|(1/B_i)'|\le C$ and $|S_i'|\le C B_i^2$. Hence for $|t|b_i(0)\le c$ and $Cc\le1/2$,
\[
 B_i(t)\le\frac{B_i(0)}{1-C|t|B_i(0)}\le2B_i(0),
 \qquad |S_i(t)|\le |S_i(0)|+4C|t|B_i(0)^2\le C' b_i(0)
\]
as long as $F(t)>0$. Integrating $(\log F)'=S_i$ gives
$\ee^{-C'c}\le F(t)/F(0)\le\ee^{C'c}$ there. A first zero in the specified segment would contradict continuity and this positive lower bound. Step 2 at each center on the segment now yields
\[
 \sup_{|t|b_i(0)\le c}|F'''(t)|\le C''F(0)b_i(0)^3 .
\]
Use $F'(0)/F(0)=S_i(0)$ and $F''(0)/F(0)=S_i(0)^2-J_{ii}(0)$ in Taylor's formula with error at most $|a|^3\sup|F'''|/6$. This proves \eqref{taylorbound}.
\end{proof}

\subsection{Replacement at all coordinates}
For probability measures $P_0,P_1$ write $\TV(P_0,P_1)=\sup_E|P_0(E)-P_1(E)|$, the supremum being over measurable events. The following estimate is the part of the argument that gains a logarithm.

\begin{prop}\label{replacement}
Let $W_0,W_1$ be real random variables with $|W_b|\le K$ for $b=0,1$, where $K\ge1$, and
\[
 \E W_0=\E W_1=\mu_1,\qquad \E W_0^2=\E W_1^2=\mu_2 .
\]
Fix an integer $L\ge1$ and $a_j=a_0 2^j$ for $0\le j<L$, with $a_0>0$. Choose $\lambda>0$ such that
\[
            w_j=\frac{\lambda}{L a_j^2},\qquad \sum_{j=0}^{L-1} w_j\le1/2.
\]
For every Borel set $A\subseteq\R$ define
\[
 \nu_b(A)=\left(1-\sum_j w_j\right)\one_{\{0\in A\}}
             +\sum_j w_j\PP(a_j W_b\in A).
\]
Let $X_b=G+V_b$ where $G$ has the first product density in \eqref{dens} and $V_b$ is independent of $G$ with $D$ independent coordinates of law $\nu_b$. For the same deterministic strategy making $q$ adaptive linear measurements under either hypothesis, write $\cL_b$ for its transcript law on input $X_b$. Then
\begin{equation}\label{replace}
             \TV(\cL_0,\cL_1)\le C_K\,\lambda q/L .
\end{equation}
\end{prop}
\begin{proof}
It suffices to prove the assertion for the orthonormal histories of Section~\ref{info}. Indeed an event for the original answers pulls back to an event for the new answers, so total variation cannot increase upon returning to the original answers. If $q>D$, reading all $D$ coordinates suffices to simulate the strategy and the bound with $D$ implies the one with $q$. For $q=0$ both laws coincide.

\emph{Step 1. Replace a single coordinate at a common center.}
Fix a Borel event $E\subseteq\R^q$. For $z\in\R^D$ put
\[
 \Delta_i(z;E)=\left|\int_{\R}\PP_{z+ue_i}(E)\dd(\nu_1-\nu_0)(u)\right|,
 \quad D_i(z,y)=b_i(z,y)+M_i(z,y).
\]
Take $b_i=0$ where $p_z(y)=0$. All functions in this display are measurable, by the integral formulas and Lemma~\ref{max}. In particular no measurable choice of an optimizing event is needed. Write $D_i=D_i(z,Y)$. By \eqref{doob}, \eqref{bloc} and $(a+b)^2\le2a^2+2b^2$,
\begin{equation}\label{combined}
 \sum_{i=1}^D \E_z D_i^2\le Cq
 \qquad\text{for every fixed }z.
\end{equation}

At scale $j$ write $p_{b,j}(y)=\E[p_{z+a_j W_b e_i}(y)]$ and use the same set for both laws,
\[
 A_j=\{y:p_z(y)>0,\ K a_j D_i(z,y)\le c\},
\]
where $0<c<1$ is from Lemma~\ref{taylor}. On $A_j$ the lemma applies to every possible shift. For $b=0,1$,
\[
 \left|\frac{p_{b,j}(y)}{p_z(y)}
 -1-a_j\mu_1 S_i-\frac{a_j^2\mu_2}{2}(S_i^2-J_{ii})\right|
 \le C K^3a_j^3 D_i(z,y)^3 .
\]
Subtracting these expansions and integrating over $A_j\cap E$ bounds the absolute difference there by
$2CK^3 a_j^3\E_z[D_i^3\one_{\{K a_jD_i\le c\}}]$.

On $A_j^c$ we compare probabilities directly, including points of zero reference density. For $0<|u|\le Ka_j$, $\{M_i\ge 1/|u|\}\subseteq\{Ka_jD_i>c\}$ under $\PP_z$. Hence \eqref{tail} with $\eta=1$ gives
\[
 \PP_{z+ue_i}(A_j^c)\le
 \ee\PP_z(A_j^c)+2\ee\PP_z(M_i\ge 1/|u|)
 \le3\ee\,\PP_z(Ka_jD_i>c).
\]
The last bound is also valid at $u=0$. Average over the shifts and add the two upper bounds for $A_j^c\cap E$.

\emph{Step 2. Sum over scales.}
The common mass at zero cancels. Using the weights $w_j$ gives
\[
 \Delta_i(z;E)\le \frac{C_K\lambda}{L}\,
 \E_z\left[\sum_{j:Ka_jD_i\le c}a_jD_i^3+
           \sum_{j:Ka_jD_i>c}a_j^{-2}\right].
\]
For $D_i>0$ put $t=c/(KD_i)$. The first sum is at most $2tD_i^3$ and the second at most $4/(3t^2)$ by the two geometric series. Both are bounded by $C_K D_i^2$ and both vanish when $D_i=0$. Consequently \eqref{combined} gives
\begin{equation}\label{commoncenter}
 \sum_{i=1}^D\Delta_i(z;E)\le \frac{C_K'\lambda q}{L}.
\end{equation}
It is essential here that all the summands use the same center $z$.

\emph{Step 3. Recover the product laws.}
For $0\le t\le1$ define $\nu_t^*=(1-t)\nu_0+t\nu_1$. Let $Z=(Z_1,\ldots,Z_D)$ have independent coordinates of law $\nu_t^*$, and let $Z^{(i)}=Z-Z_i e_i$. Use $\E_t^*$ for expectation over $Z$. The function
\[
 F_E(t)=\int_{\R^D}\PP_z(E)\prod_{i=1}^D\dd\nu_t^*(z_i)
\]
is a polynomial of degree at most $D$ with $F_E(b)=\cL_b(E)$ for $b=0,1$. Differentiating one factor at a time gives
\[
 F_E'(t)=\sum_{i=1}^D\E_t^*
 \left[\int_{\R}\PP_{Z^{(i)}+ue_i}(E)\dd(\nu_1-\nu_0)(u)\right].
\]
The centers $Z^{(i)}$ in this expression differ with $i$. To apply \eqref{commoncenter}, use the independence of $Z^{(i)}$ and $Z_i$ and the fact that $\nu_t^*(\{0\})\ge1/2$. Namely,
\[
 \E_t^*[\Delta_i(Z;E)\one_{\{Z_i=0\}}]
  =\nu_t^*(\{0\})\,\E_t^*\Delta_i(Z^{(i)};E)
  \ge\tfrac12\,\E_t^*\Delta_i(Z^{(i)};E).
\]
It follows that
\[
 |F_E'(t)|\le\sum_i\E_t^*\Delta_i(Z^{(i)};E)
 \le 2\E_t^*\sum_i\Delta_i(Z;E)\le 2C_K'\lambda q/L .
\]
Integrate from zero to one and take the supremum over $E$ to get \eqref{replace}.
\end{proof}

\section{A logarithmic lower bound for linear functions}\label{linear}
For $w\in\R^d$ let $w_i^-=\max\{-w_i,0\}$, $w_i^+=\max\{w_i,0\}$. We first relate the testing promise to the coefficients.

\begin{lem}\label{linear-distance}
For independent uniforms $U_i$ on $[-1/2,1/2]$,
\begin{equation}\label{linear-eq}
        d_p(w\cdot x)^p=\E\left|\sum_i w_i^- U_i\right|^p .
\end{equation}
For each $0<\delta<c_p$ there exists $\eta>0$ depending on $p,\delta$ such that the $p$th root in \eqref{linear-eq} is at least $(c_p-\delta)|w^-|$ if $\max_i w_i^-\le\eta |w^-|$.
\end{lem}
\begin{proof}
Take $g_0(x)=w^+\cdot x-\sum_i w_i^-/2$. It is monotone, with residual $r(x)=w\cdot x-g_0(x)=-\sum_i w_i^-(x_i-1/2)$. Let $I=\{i:w_i<0\}$ and fix all coordinates outside $I$. Under the remaining uniform product measure, $g_0$ is constant and the residual has a symmetric distribution. Put
\[
 \psi(t)=p\,\operatorname{sgn}(t)|t|^{p-1}\quad(t\ne0),\qquad
 \operatorname{sgn}(t)=t/|t|\quad(t\ne0),\qquad \psi(0)=0 .
\]
The function $\psi(r)$ is nonincreasing in the remaining coordinates and has mean zero. For $g\in\cM_p$, $g-g_0$ is nondecreasing in them. Their conditional product mean is nonpositive. Indeed in one variable the covariance of oppositely ordered functions $a,b$ is
$\E[(a(U)-a(U'))(b(U)-b(U'))]/2\le0$ with $U,U'$ independent uniform on $[0,1]$. For a product of intervals apply this inequality in the last coordinate and repeat on the two resulting averages, which retain their respective orders. This includes the trivial case $I=\varnothing$. The supporting-line inequality
$|r-(g-g_0)|^p\ge |r|^p-\psi(r)(g-g_0)$ holds also at $p=1$ and $r=0$. Integrating proves optimality of $g_0$ and hence \eqref{linear-eq}.

For the second assertion normalize $|w^-|=1$, as the zero case is immediate. Write $T=\sum_i w_i^- U_i$. Replace the $U_i$ one at a time by independent copies of $Z/\sqrt{12}$, independent of the uniforms. For a smooth compactly supported function $\phi$, condition on the sum excluding the changed term and use Taylor expansion to order two. The constant, linear and quadratic terms cancel because both variables have mean zero and variance $1/12$. The final sum has the law of $Z/\sqrt{12}$, by multiplying the Gaussian characteristic functions $\E\exp(\mathrm i tZ)=\exp(-t^2/2)$, $\mathrm i^2=-1$. Thus $|\E\phi(T)-\E\phi(Z/\sqrt{12})|$ is at most
\[
 \frac{\sup|\phi'''|}{6}
    (\E|U_1|^3+12^{-3/2}\E|Z|^3)\sum_i(w_i^-)^3
 \le C_\phi\max_i w_i^- .
\]
For a concrete cutoff let $\theta(t)=\exp(-1/t)$ for $t>0$ and zero otherwise, $\chi(t)=\theta(t)/(\theta(t)+\theta(1-t))$ and
\[
 \phi_n(x)=|x|^p\chi(2n|x|-1)\chi(2-|x|/n),\qquad n\ge1 .
\]
These functions are smooth, vanish near zero, and satisfy $0\le\phi_n(x)\le |x|^p$ with equality to $|x|^p$ on $1/n\le |x|\le n$. By dominated convergence choose $n$ so that $\E\phi_n(Z/\sqrt{12})>(c_p-\delta)^p$. Now choose $\eta>0$ so small that subtracting $C_{\phi_n}\eta$ preserves the inequality. This proves the claimed uniform bound.
\end{proof}

\begin{prop}\label{affine}
Fix $p,\tau_0$ as in Theorem~\ref{joint} and take $d$ sufficiently large in terms of these parameters. For $1/\sqrt d\le\tau\le\tau_0$, even for linear inputs and arbitrary exact linear measurements,
\begin{equation}\label{affineq}
          q\gtrsim_{p,\tau_0}\tau^{-2}(1+\log(\tau\sqrt d)).
\end{equation}
For $0<\tau\le1/\sqrt d$ the same model requires $\Omega_{p,\tau_0}(d)$ measurements.
\end{prop}
\begin{proof}
We choose the parameters to ensure that almost all of the perturbation energy under the alternative can lie in negative coordinates. For $b>2$ let $W_1$ take values $-b,2/b$ with probabilities $b^{-2},1-b^{-2}$. Then
\[
 m=\E W_1=1/b-2/b^3>0,\quad
 s=\E W_1^2=1+4(1-b^{-2})/b^2,\quad \E (W_1^-)^2=1.
\]
Let $W_0$ be $s/m$ with probability $m^2/s$, and zero otherwise. Then $\E W_0=m$, $\E W_0^2=s$, and $0\le W_0\le s/m$. We may take $K=\max\{b,s/m\}$ in Proposition~\ref{replacement}. Write $g_2=\E G_1^2=(k+1)(k+2)$ for the first density in \eqref{dens}. Choose $b$ sufficiently large, $0<\delta<\min(1,c_p)$ sufficiently small and $A$ sufficiently large, in that order, so that
\begin{equation}\label{margin}
       (c_p-\delta)^2(1-\delta)>g_2/A+\tau_0^2 s+\delta .
\end{equation}
This is possible since $s\to1$ and $\tau_0<c_p$. All ensuing constants can depend on $p,\tau_0$.

Put $H_*=\tau\sqrt d$. Initially suppose $H_*\ge H_0$ for a sufficiently large constant $H_0$. Apply Proposition~\ref{replacement} with $D=d$ and
\[
 L=1+\floor{\tfrac12\log_2 H_*},\qquad
 \lambda=A\tau^2,\qquad a_j=a_0 2^j,
 \qquad a_0^2\ge 4 A\tau_0^2+1
\]
where $a_0$ is a fixed constant. Then $\sum_j w_j\le4A\tau_0^2/(3La_0^2)\le 1/2$ and $a_{L-1}\le a_0\sqrt{H_*}$. For either hypothesis $l=0,1$ use the input
\begin{equation}\label{normalize}
     f_l(x)=\frac{X_l\cdot x}{\sqrt{d\,B_\tau}},\qquad
      B_\tau=g_2+A\tau^2s+\delta A .
\end{equation}
This normalization is deterministic and common to the two hypotheses.

We give the concentration estimates explicitly. For a coordinate $V$ of either perturbation,
\[
 \E|V|\le C\tau^2/L,\qquad \E V^2=A\tau^2 s,\qquad
 \E V^4\le C\tau^2 H_*/L .
\]
Indeed $\E|V|^r=(\lambda/L)\E|W_l|^r\sum_{j=0}^{L-1}a_j^{r-2}$ for $r=1,2,4$. Independence and $(x+y)^4\le8(x^4+y^4)$ give
\[
 \E[((X_l)_i)^2]=g_2+2(k+1)\E V+A\tau^2 s
 \le g_2+A\tau^2s+C\tau^2/L,\quad
 \E[((X_l)_i)^4]\le C(1+\tau^2H_*/L).
\]
Under the alternative $\E(V^-)^2=A\tau^2$. For $G_i\ge0$ the inequality $0\le (V^-)^2-((G_i+V)^-)^2\le 2 G_i V^-$ follows by considering $G_i\le V^-$ and $G_i>V^-$. Thus
\[
 \E[((X_1)_i^-)^2]\ge A\tau^2-C\tau^2/L,\qquad
 \E[((X_1)_i^-)^4]\le C\tau^2 H_*/L .
\]
Take $H_0$ large enough that the expectation errors are at most $\delta A\tau^2/2$ for the negative energy and $\delta A/2$ for the total. By independence and the bound $\PP(|T-\E T|\ge t)\le\Var(T)/t^2$,
\begin{align*}
 \PP\{|X_l|^2>d B_\tau\}&\le C(1+\tau^2 H_*/L)/d,\\
 \PP\{|X_1^-|^2<d(1-\delta)A\tau^2\}&\le C H_*/(L d\tau^2)=C/(L H_*).
\end{align*}
The first bound is at most $C(d^{-1}+\tau_0^3/\sqrt d)$ and the second at most $C/H_0$. Thus both can be made uniformly small by first fixing $H_0$ sufficiently large and then taking $d$ sufficiently large. Also $\max_i(X_1)_i^-\le b a_0\sqrt{H_*}$, while the desired lower bound on $|X_1^-|$ is $\sqrt{(1-\delta)A}\,H_*$. Increasing $H_0$ once more ensures the hypothesis of Lemma~\ref{linear-distance}. On these good inputs $f_l$ is $1$-Lipschitz, $f_0$ is monotone, and by \eqref{margin}
\[
       d_p(f_1)\ge(c_p-\delta)\frac{\sqrt{(1-\delta)A}\,\tau}{\sqrt{B_\tau}}>\tau .
\]

Take the total exceptional probability on each side at most $1/40$. Use the original, unconditioned input laws. Define the strategy on all histories, truncating to its query cap and assigning arbitrary measurable decisions if necessary off the promise. If $\alpha_l$ is its rejection probability under law $l$ including its coins, then
\[
 \alpha_1-\alpha_0\ge (39/40)(2/3)-(1/3+1/40)>1/4 .
\]
On the other hand a value at $x$ and a derivative in direction $v$ in \eqref{normalize} are linear measurements of $X_l$ with known rows $x/\sqrt{d B_\tau}$ and $v/\sqrt{d B_\tau}$. The same rescaling works for any measurement of the coefficients. For each fixed seed the difference in rejection probabilities is at most \eqref{replace}. Averaging this bound over the seed gives
\[
 1/4<\alpha_1-\alpha_0\le C_K A\tau^2 q/L .
\]
This proves \eqref{affineq} when $H_*\ge H_0$, since $L\asymp 1+\log H_*$.

Finally, for $\tau\le H_0/\sqrt d$ apply the result at $H_0/\sqrt d\le\tau_0$ for large $d$. Every tester for the smaller threshold works at that larger one. This gives $\Omega_{p,\tau_0}(d)$, proving both assertions since $\tau^{-2}(1+\log H_*)=d(1+\log H_*)/H_*^2\le d$ for $H_*\ge1$.
\end{proof}

\section{Smaller distance thresholds}\label{small}
An affine family $x\mapsto b+w\cdot x$ alone cannot give a lower bound larger than $d+1$, since values at zero and the coordinate vectors determine every affine function. We use a collection of smooth functions with disjoint supports. Each active region conceals an entire row of unknown coefficients.

\begin{lem}\label{cells}
For positive integers $N,d$ put $\rho=10^{-3}N^{-1/d}$. There exist $m\ge N/8$ smooth functions $g_l:\R^d\to[0,1]$, $1\le l\le m$, with pairwise disjoint supports and $|\partial_i g_l|\le1/\rho$. For each $l$ there is a measurable set $C_l\subset Q$ of volume at least $1/(8N)$ such that
\begin{equation}\label{core}
            x\in C_l,\quad\sum_i|x_i-y_i|\le\rho
                           \quad\Longrightarrow\quad g_l(y)=1 .
\end{equation}
\end{lem}
\begin{proof}
For independent centers $c_l$ uniform on $Q$, initially $1\le l\le N$, put
\[
 D_l(x)=\sum_i\dist(x_i-(c_l)_i,\mathbb Z),\qquad
 \dist(t,\mathbb Z)=\inf_{n\in\mathbb Z}|t-n|.
\]
For fixed $x$, each $D_l(x)$ has the law of the sum of $d$ independent uniforms on $[0,1/2]$, since $\PP(\dist(x_i-(c_l)_i,\mathbb Z)\le u)=2u$ for $0\le u\le 1/2$. This also holds for a fixed center and uniform $x$. Write $F(t)$ for its distribution function and take $T$ with $F(T)=1/(2N)$. The simplex volume bound $F(T)\le(2T)^d/d!$ follows by dropping the upper coordinate bounds and integrating one coordinate at a time. Thus $T\ge d N^{-1/d}/(4\ee)$ by $\log(d!)\ge\int_1^d\log t\dd t\ge d\log(d/\ee)$. Scale the sublevel set $\{v\in[0,1/2]^d:\sum_i v_i\le T\}$ toward zero by $1-6\rho/T$. Since $6d\rho/T\le24\ee/1000<1/4$ and $(1-u)^d\ge1-du$ for $0\le u\le1$, this gives
\[
 F(T-6\rho)\ge (1-6\rho/T)^d F(T)\ge \tfrac34 F(T).
\]
Let $C_l=\{x\in Q:D_l(x)\le T-6\rho,\ D_r(x)\ge T\text{ for all }r\ne l\}$. Writing $|C_l|=\int_Q\one_{C_l}(x)\dd x$, independence gives
\[
 \E|C_l|=F(T-6\rho)(1-1/(2N))^{N-1}\ge3/(16N).
\]
Always $|C_l|\le1/(2N)$. Thus for $H=\#\{l:|C_l|\ge1/(8N)\}$ we have
$3/16\le \E\sum_l |C_l|\le 1/8+3\E H/(8N)$, giving $\E H\ge N/6$. Retain $m=H\ge N/8$ centers from a realization with $H\ge N/6$, relabeling the retained centers first.

For each retained center put
\[
 A_l(x)=\min\big(\{T-3\rho-D_l(x)\}\cup\{D_r(x)-T+5\rho/2:r\ne l\}\big).
\]
All $N$ original centers enter this minimum. Since $|\dist(t,\mathbb Z)-\dist(s,\mathbb Z)|\le|t-s|$, the change of $A_l$ is bounded by the sum of absolute coordinate changes. Define
\[
 r=\frac{\rho}{8\sqrt d},\qquad
 \xi(v)=\frac{\theta(1-|v|^2/r^2)}
              {\int_{\R^d}\theta(1-|u|^2/r^2)\dd u},\qquad
 g_l(x)=\int_{\R^d}\max(0,\min(1,A_l(x-v)/\rho))\,\xi(v)\dd v ,
\]
where $\theta$ is the smooth cutoff in Lemma~\ref{linear-distance}'s proof. The density $\xi$ vanishes outside $\sum_i|v_i|\le\rho/8$. Moving derivatives onto $\xi$ proves smoothness, and averaging preserves the coordinate Lipschitz bound $1/\rho$. Every point in the support $\overline{\{x:g_l(x)\ne0\}}$ satisfies $A_l\ge-\rho/8$, forcing $D_l\le T-23\rho/8$ and $D_r\ge T-21\rho/8$ for $r\ne l$. Thus the supports are disjoint. On $C_l$ we have $A_l\ge5\rho/2$. The displacement in \eqref{core} plus smoothing costs at most $9\rho/8$ in the sum of absolute coordinates. This leaves $A_l\ge\rho$ throughout the integral, proving \eqref{core}.
\end{proof}

\begin{prop}\label{tiny}
For $0<\tau\le 1/\sqrt d$ the second bound in \eqref{lb} holds for smooth functions.
\end{prop}
\begin{proof}
Take the functions in Lemma~\ref{cells} and an $m$ by $d$ matrix $B$ with rows $B_l$. Use
\begin{equation}\label{wave}
 f_B(x)=\frac1{32\sqrt d}
    \left(3\sum_{j=1}^d x_j+\rho\sum_{l=1}^m
             g_l(x)\sin(B_l\cdot x/\rho)\right).
\end{equation}
Under the null take independent entries from the second density in \eqref{dens}. Under the alternative add $16$ at one uniformly random matrix position. By disjointness at most one row contributes at any point. Writing $\alpha_l=B_l\cdot x/\rho$, we have
\[
 32\sqrt d\,\partial_j f_B(x)=3+\sum_l
 \big[\rho(\partial_j g_l)(x)\sin\alpha_l+g_l(x)(B_l)_j\cos\alpha_l\big].
\]
The one possible nonzero summand has absolute value at most $1+|(B_l)_j|$. Under the null all derivatives are nonnegative, and under either law the functions are $1$-Lipschitz since $(3+1+17)/32<1$.

If position $(l,i)$ changes, on the line through $x\in C_l$ parallel to $e_i$ we can take an interval of length $\rho$ starting or ending at $x_i$ and lying in $[0,1]$. On this interval $g_l=1$. After removing a constant, setting $t$ equal to the displacement from the left endpoint divided by $\rho$ and multiplying by $32\sqrt d/\rho$, put $a=B_l\cdot x_{\rm left}/\rho$ for the left endpoint $x_{\rm left}$ and $b=(B_l)_i$. The rescaled function is
\[
                  3t+\sin(a+bt),\qquad 0\le t\le1,\quad 15\le b\le17 .
\]
The phase interval has length at least $15>4\pi$ and thus contains a full period $[2n\pi,2(n+1)\pi]$ for some integer $n$. Pair $t$ with $t+\pi/b$ when $|a+bt-2n\pi-\pi/2|\le 1/4$. These two intervals are disjoint, each has length $1/(2b)\ge1/34$, and the first value exceeds the second by at least $2\cos(1/4)-3\pi/15>1$. For any nondecreasing approximation the two absolute errors sum to at least this drop. Integration gives an $L^1$ error at least $c=1/34$, hence the same $L^p$ bound by Jensen's inequality.

For every monotone $g$, integrate the resulting lower bound over $x\in C_l$ using the larger interval $|s-x_i|\le\rho$ intersected with $[0,1]$. Indeed for $x^{(i,s)}=x+(s-x_i)e_i$ and $h=|f_B-g|^p$ we have by Fubini
\[
 \int_{C_l}\int_0^1\one_{\{|s-x_i|\le\rho\}} h(x^{(i,s)})\dd s\dd x
 \le 2\rho\int_Q h(y)\dd y ,
\]
since for fixed $s$ and the other coordinates the available $x_i$ have length at most $2\rho$. Consequently
\[
 2\rho\|f_B-g\|_{L^p(Q)}^p\ge
 |C_l|\rho\left(\frac{c\rho}{32\sqrt d}\right)^p,\qquad
 d_p(f_B)\ge \kappa_p d^{-1/2}N^{-1/d-1/p}
\]
with $\kappa_p=(10^{-3}c/32)\,16^{-1/p}\in(0,1)$ independent of $N,d$.

At any query $x$, a value is determined by at most one linear measurement $B_l\cdot x$. A directional derivative additionally uses at most $B_l\cdot v$, since the functions $g_l$ and their derivatives are known. Thus $q$ queries can be simulated by $2q$ adaptive linear measurements on $D=md$ unknown entries. Apply Lemma~\ref{max} with $z=0$, $a=16$ and $\eta=\log(6/5)$ to rejection, averaging uniformly over all $D$ positions and the tester's random coins. If $2q>D$ the desired order $q\gtrsim D$ is immediate. Otherwise use the orthonormal simulation of Section~\ref{info}. For every fixed seed, the rejection event in this simulation is the same set for all choices of the shifted position. By $\PP_0(M_i\ge\eta/16)\le(16/\eta)^2\E_0 M_i^2$, \eqref{doob} and \eqref{budgeteq}, the alternative rejection probability is at most
\[
 \frac65\cdot\frac13+\frac{2\ee^\eta 16^2}{D\eta^2}
                \sum_{i=1}^D \E_0 M_i^2
 \ \le\ \frac25+Cq/D
\]
with the sum also averaged over the coins. Whenever the alternative is far this probability must be at least $2/3$, proving $q\gtrsim dN$.

For $\tau\sqrt d\le\kappa_p$ take $N=\floor{(\kappa_p/(\tau\sqrt d))^{pd/(d+p)}}$. It is at least half the unrounded expression, and $\kappa_p^{pd/(d+p)}\ge\kappa_p^p$. For $\kappa_p<\tau\sqrt d\le1$ use the last assertion of Proposition~\ref{affine} since $(\tau\sqrt d)^{-pd/(d+p)}\le\kappa_p^{-p}$. This proves the second line of \eqref{lb}.
\end{proof}

\paragraph{Expected query counts.}
Suppose a tester uses a random number $T$ of queries with $\sup_f\E T\le q$ over the promised inputs. Truncate at $\floor{48q}$ queries and accept on interruption. For $q>0$ the probability of interruption is at most $1/48$ on each promised input, by $\PP(T>48q)\le\E T/(48q)$. The rejection probability on the null cannot increase. In Proposition~\ref{affine} the gap is still at least
\[
 (39/40)(2/3-1/48)-(1/3+1/40)>1/4 .
\]
In Proposition~\ref{tiny} we have $2/3-1/48>2/5$. Both lower bounds therefore apply to $48q$. For $q=0$ no procedure can satisfy both promises whenever both classes are nonempty. The upper bounds already use deterministic caps.

\section{Upper bounds from signed differences}\label{upper}
We recall the grid argument and the adaptive signed-difference tester from \cite[Sections 7, 8 and 10]{Light} so the fixed-threshold conclusion can be checked here. We change the distribution of subset sizes for Corollary~\ref{jointcor}. The only analytic estimate we take from \cite{Light} is \eqref{directed}, used solely for that corollary. Write $\nabla^- f=((\partial_i f)^-)_{i=1}^d$, where $\partial_i f$ denotes the $i$th partial derivative. In this section $\|h\|_p=(\E |h|^p)^{1/p}$ uses uniform measure on the indicated cube or finite grid.

The tester has three tasks. It samples points and coordinate subsets, tries to locate a subset with one large negative derivative, and finally checks an actual decrease at the winning point. Smooth approximations and derivative estimates are used only in the analysis. The implementation at the end of this section specifies how all the step sizes are chosen before any answers are observed.

\subsection{Reduction to a negative gradient}
For a smooth $g$ on $Q$ we have
\begin{equation}\label{square}
             d_2(g)^2\le \int_Q |\nabla^- g|^2\dd x .
\end{equation}
On the grid $G_n=\{1,\ldots,n\}^d$ use the inner product $(u,v)=n^{-d}\sum_{x\in G_n}u(x)v(x)$ for real arrays. Define
\[
 C_i=\{u:u(x)\le u(x+e_i)\text{ for }x,x+e_i\in G_n\},\qquad
 P_i u=\arg\min_{v\in C_i}\|u-v\|_2^2 .
\]
The minimizer exists by compactness of bounded closed sublevel sets in finite dimension and is unique by strict convexity on the convex set $C_i$. For $a=P_i u$, $(u-a,c-a)\le0$ for $c\in C_i$ by differentiation along the segment. With $b=P_i v$, testing each projection against the other gives $\|a-b\|_2^2\le(u-v,a-b)$, so $P_i$ is nonexpansive. Testing against the pointwise minimum $\min(a,b)$ at $a$ and maximum $\max(a,b)$ at $b$ gives $\|(a-b)^+\|_2^2\le(u-v,(a-b)^+)$. Thus $u\le v$ implies $P_i u\le P_i v$. The minimization separates into identical operations on lines parallel to $e_i$. Consequently $P_i C_j\subseteq C_j$ for $i\ne j$ by applying this order property to neighboring parallel lines.

Put $r_i(u)=u-P_i u$, $E_i(u)=\|r_i(u)\|_2^2/2$ and $E=\sum_i E_i$. Comparing convex combinations of projections proves convexity of $E_i$. Using $P_i u$ as competitor at $u+h$ and $P_i(u+h)$ at $u$ gives
\[
 (r_i(u+h),h)-\|h\|_2^2/2\le E_i(u+h)-E_i(u)
 \le (r_i(u),h)+\|h\|_2^2/2.
\]
Thus $\nabla E_i=r_i$ in the normalized inner product, as $\|r_i(u+h)-r_i(u)\|_2\le2\|h\|_2$. For $i\ne j$, $2E_i(P_j u)\le\|P_j u-P_jP_i u\|_2^2\le2E_i(u)$. Convexity at $u$ with competitor $P_j u$ now gives
\[
 (r_i(u),r_j(u))\ge E_i(u)-E_i(P_j u)\ge0,\qquad \|\nabla E(u)\|_2^2\ge2E(u).
\]
Let $v'=-\nabla E(v)$, $v(0)=u$. For existence and uniqueness one can iterate $v\mapsto u-\int_0^\cdot\nabla E(v(t))\dd t$ on continuous paths on $[0,1/(4d)]$ with the supremum norm. The map contracts distances by at most $1/2$ since $\nabla E$ is $2d$-Lipschitz. Its iterates converge by the geometric series and the construction restarts with the same interval length. Along the path, writing $E=E(v(t))$, we have
\[
 E'=-\|v'\|_2^2\le-2E,\qquad
 -(\sqrt{2E})'=\frac{\|v'\|_2^2}{\sqrt{2E}}\ge\|v'\|_2\quad (E>0).
\]
If $E$ reaches zero the path is constant thereafter. Thus $\int_0^\infty\|v'\|_2\dd t\le\sqrt{2E(u)}$ and $E(v(t))\le E(u)\ee^{-2t}$. The path converges to a point of every $C_i$, proving
$\inf_{w\in\cap_i C_i}\|u-w\|_2^2\le\sum_i\|r_i(u)\|_2^2$.

Take $u$ to be the array of averages of $g$ on boxes $\prod_j[(x_j-1)/n,x_j/n]$ indexed by $x\in G_n$. On an $i$-line with restriction $w$, the function $w(t)+\int_0^t(w'(s))^-\dd s$ is nondecreasing, with squared error at most $\int_0^1((w')^-)^2$ by Cauchy--Schwarz. Its box averages on all lines give a competitor in $C_i$ and Jensen's inequality gives $\|r_i(u)\|_2^2\le\int_Q((\partial_i g)^-)^2$. Monotone arrays extend to monotone step functions by assigning boundary points consistently to the upper interval, with $1$ in the last interval. The step function of box averages converges uniformly to $g$. This proves \eqref{square}.

For $p\le2$, $d_2(g)\ge d_p(g)$ by comparison of norms. For $p>2$ and fixed $\tau$, there exists $a_{p,\tau}>0$ independent of $d$ such that for smooth $1$-Lipschitz $g$,
\begin{equation}\label{fixedp}
           d_p(g)\ge3\tau/4\quad\Longrightarrow\quad d_2(g)\ge a_{p,\tau}.
\end{equation}
Indeed adding any constant to both the input and its competitors preserves $d_p$ and $d_2$. Subtract the integral of $g$. For a smooth $w$, $\Var(w)\le\int|\nabla w|^2$ follows by conditioning successively on the coordinates, using $\Var(w)\le\int |w'|^2$ on a line by Cauchy--Schwarz and Jensen's inequality on the derivatives of the averages. In detail use $\Var(w)=\E\Var(w\mid x_1,\ldots,x_{d-1})+\Var(\E[w\mid x_1,\ldots,x_{d-1}])$ and induction. Thus $\E g^2\le1$ and for integers $j\ge2$,
\[
 \E |g|^{2j}\le j^2\E|g|^{2j-2}+(\E g^j)^2\le (j^2+1)\E|g|^{2j-2}.
\]
The last step uses Cauchy--Schwarz on $g^{j-1}g$. For $T>0$ let $[s]_T=\max(-T,\min(s,T))$. Take an integer $j>p/2$, let $C_j=\prod_{i=2}^j(i^2+1)$ and put $T=(C_j(4/\tau)^p)^{1/(2j-p)}$. Then $\|g-[g]_T\|_p^p\le C_j T^{p-2j}=(\tau/4)^p$. For every monotone $w$, $[w]_T$ is monotone and
$\|[g]_T-[w]_T\|_p^p\le(2T)^{p-2}\|g-w\|_2^2$. Since $d_p([g]_T)\ge\tau/2$, taking the infimum over $w\in\cM_2$ proves \eqref{fixedp} with $a_{p,\tau}=(\tau/2)^{p/2}(2T)^{1-p/2}$.

Only for the stronger joint bound \eqref{jrate}, we invoke the following inequality for Lipschitz functions, with $1\le p<2$, from \cite[Theorem 1 and Proposition 12, Eq.~(5.4)]{Light}:
\begin{equation}\label{directed}
        d_p(g)\le C_p\left(\int_Q|\nabla^-g|^p\dd x\right)^{1/p},
        \qquad C_1=1/2,\quad C_p=\pi/(2\sqrt{2\pi})\ (1<p<2).
\end{equation}
To unify notation, choose an exponent $s$ and $0<a\le 1/2$ so that $\int_Q|\nabla^-g|^s\ge a^s$ whenever $d_p(g)\ge3\tau/4$ and $g$ is smooth and $1$-Lipschitz. For Theorems~\ref{main} and \ref{joint} take $s=2$, with $a=\tau/2$ for $p\le2$ and $a=\min(1/2,a_{p,\tau})$ for $p>2$ (only fixed $\tau$ is needed in the latter case). For Corollary~\ref{jointcor} take $s=p$, $a=\tau/2$, by \eqref{directed}.

\subsection{An experiment using values at a random scale}
Extend $f$ to the period-two torus $(\R/2\mathbb Z)^d$ by $\tilde f(x)= f((\dist(x_i,2\mathbb Z))_i)$, where $\dist(t,2\mathbb Z)=\inf_{j\in\mathbb Z}|t-2j|$. This reflection is $1$-Lipschitz. Define $g_h(x)=\E\tilde f(x+hZ_d)$ for independent standard normal coordinates of $Z_d$. It is smooth by differentiation of the Gaussian kernel, $1$-Lipschitz by averaging, and $\sup_{x\in Q}|g_h(x)-f(x)|\le h\E |Z_d|\le h\sqrt d$. Set $u=\nabla g_h(x)$ for all $x\in Q$, so $|u|\le1$. For $v\in\{-1,0,1\}^d$, put $Q_h=[h,1-h]^d$ and
\[
A(v)=\frac{f(x+hv)-f(x)}h,\qquad x\in Q_h.
\]
Only $A(v)$ is observed. For $0<h_0<1/2$, $h_l=2^{-l}h_0$ and any fixed $v$,
\begin{equation}\label{fourier}
 \sum_{l\ge0}\int_{Q_{h_l}}|A(v)-v\cdot\nabla g_{h_l}(x)|^2\dd x\le64d^2
 \quad\text{with }h=h_l\text{ in }A .
\end{equation}
Put $U_h=h^{-2}\int_Q|f-g_h|^2$ and $V_h=h^2\int_Q\sum_{i,j}|\partial_{ij}g_h|^2$, with $\partial_{ij}=\partial_i\partial_j$. Write $r_h=f-g_h$. The error in \eqref{fourier} is
\[
 \frac{r_h(x+hv)-r_h(x)}h+
 h\int_0^1 (1-t)\sum_{i,j}v_i v_j\partial_{ij}g_h(x+thv)\dd t .
\]
The integral of the square of the first term is at most $4U_h$. For the second term Cauchy--Schwarz, $\sum_{i,j}v_i^2v_j^2\le d^2$ and $Q_h+thv\subseteq Q$ give an upper bound $d^2 V_h$ on the integral of its square. Thus the integral of the squared error is at most $8U_h+2d^2V_h$.

Both integrands defining $U_h,V_h$ are even in each coordinate after reflection, so their cube integrals equal their normalized torus integrals. For $m\in\mathbb Z^d$, $\xi_m=\pi m$, use the coefficients
\[
 \widehat w(m)=2^{-d}\int_{[-1,1]^d} w(x)\exp(-\mathrm i\xi_m\cdot x)\dd x,
 \qquad c_m=\widehat{\tilde f}(m).
\]
Here $\widehat g_h(m)=c_m\exp(-h^2|\xi_m|^2/2)$ by Gaussian averaging, and $\widehat{\partial_j g_h}(m)=\mathrm i(\xi_m)_j\widehat g_h(m)$ by integration by parts. Parseval's identity $2^{-d}\int_{[-1,1]^d}|w|^2=\sum_m|\widehat w(m)|^2$ yields, writing $\xi=\xi_m$ inside the sum,
\[
 U_h+V_h=\sum_{m\ne0}|\xi|^2 |c_m|^2
 \left[\frac{(1-\ee^{-t^2/2})^2}{t^2}+t^2\ee^{-t^2}\right]_{t=h|\xi|}.
\]
Also $\sum|\xi|^2|c_m|^2\le1$ by applying Parseval to the gradient of the smooth $g_h$ and letting $h\downarrow0$. For $t\le1$ use $1-\ee^{-t^2/2}\le t^2/2$ and for $t\ge1$ use $t^4\ee^{-t^2}\le4\ee^{-2}<1$. The bracket is at most $2\min(t^2,t^{-2})$. The two dyadic sums on either side of $1$ are each at most $2\sum_{j\ge0}4^{-j}=8/3$. Thus $\sum_l (8U_{h_l}+2d^2V_{h_l})\le64d^2$. This proves \eqref{fourier}.

\subsection{Choosing the size of a random subset}\label{subsize}
Take $h_0\le \tau/(4\sqrt d)$. Then every $g_h$ under consideration has $d_p(g_h)\ge3\tau/4$ for a far input by the triangle inequality. The following sampling rule will be used independently at each new point. Set
\[
 \begin{aligned}
 t_0&=\max(a,d^{-1/2}),& \mathcal K&=\{2^j: j=0,1,\ldots,\floor{\log_2 d}\},\\
 w_k&=\min\{1,(t_0\sqrt{d/k})^{2-s}\},& Z_*&=\sum_{k\in\mathcal K}w_k .
 \end{aligned}
\]
Draw $k\in\mathcal K$ with probability $w_k/Z_*$ and $S$ uniformly among subsets of $k$ coordinates. At a point $x$ chosen uniformly on $Q$, call $S$ good if some $i\in S$ has
\begin{equation}\label{good}
          u_i\le-b,\qquad \sum_{j\in S\setminus\{i\}}u_j^2\le u_i^2/16,
          \qquad b=a/(4\sqrt d).
\end{equation}
This definition initially ignores the boundary check $x\in Q_h$.

\begin{lem}\label{candidate}
For every such scale, on a far input,
\begin{equation}\label{success}
           \PP_{x,S}(S\text{ good})\ge
                  2q_0,\qquad q_0=\frac{a^s t_0^{2-s}}{2^{16} Z_*}.
\end{equation}
\end{lem}
\begin{proof}
Write $z_i=u_i^-$ and $r=|u^-|$. For $z_i\ge b$ assign to $i$ the largest $k\in\mathcal K$ no larger than $dz_i^2/128$, or $1$ if none exists. At that size, inclusion has probability $k/d\ge\max(1/d,z_i^2/256)$. Conditional on inclusion, the expected sum in \eqref{good} is zero for $k=1$ and otherwise equals $\frac{k-1}{d-1}\sum_{j\ne i}u_j^2\le k/d\le z_i^2/128$ since $|u|\le1$. The chance of passing the second test is at least $7/8$ by Markov's inequality. Two different coordinates cannot both witness \eqref{good}, since that would imply $u_i^2\le u_j^2/16\le u_i^2/256$ with $|u_i|\ge b>0$. For $k\ge2$ we have $\sqrt{k/d}\le z_i$. Using the definition of $w_k$ gives
\[
 \frac{k}{d}w_k\ge\frac1{256}\max(d^{-1},z_i^2)
                         \min(1,(t_0/z_i)^{2-s}),
\]
including $k=1$ where $w_1=1$. On $r\ge a/2$, the retained $z_i\ge b$ account for at least $3r^2/4$ since $db^2=a^2/16$.

If $r\ge a/2$ and either $t_0=a$ or $r\ge t_0$, then $t_0/r\le2$. As $z_i\le r$, the last minimum is at least $2^{-(2-s)}(t_0/r)^{2-s}$. Summing the disjoint witness probabilities over $i$, using the assigned sizes $k_i$ only, gives
\[
 \PP_S(S\text{ good}\mid x)
 \ge \frac{7}{8Z_*}\sum_{i:z_i\ge b}w_{k_i}\frac{k_i}{d}
 \ge \frac{7}{8Z_*}\frac{3r^2}{4\cdot256}
                 2^{-(2-s)}(t_0/r)^{2-s}
 \ge\frac{t_0^{2-s}r^s}{2048Z_*}.
\]
If $t_0=d^{-1/2}>a$ and $a/2\le r<t_0$, at least one retained index exists. Its assigned size is one and its probability of being sampled alone is $1/(dZ_*)=t_0^2/Z_*\ge t_0^{2-s}r^s/Z_*$. Integrating the weaker bound in both cases and using $\int_{\{r\ge a/2\}} r^s\ge a^s-(a/2)^s\ge a^s/2$ gives at least $a^st_0^{2-s}/(4096 Z_*)\ge2q_0$.
\end{proof}

Choose $h_0=\min\{\tau/(4\sqrt d),q_0/(2d)\}$. A candidate consists of independent $S,x,h$, with $h$ uniform on $h_l$, $0\le l<N$ for the integer $N$ specified below. Discard $x\notin Q_h$ at a cost of probability at most $2dh_0\le q_0$. For $m$ the least power of two at least $\log(40)/q_0$, draw $m$ independent candidates. On a far input the chance of no retained good candidate is at most $(1-q_0)^m\le1/40$.

\subsection{Finding a witness}
We supply the details that avoid an extra $\log m$ in selecting a candidate. First analyze a deterministic response $A_*(v)$ at each retained candidate satisfying
\begin{equation}\label{err}
             |A_*(v)-u\cdot v|\le\Delta=b^3/(4096d)
                  \quad(v\in\{-1,0,1\}^d).
\end{equation}
Later we couple the algorithm to this analysis. A discarded candidate always returns bit zero. For a retained candidate let
\[
        W^2=b^2+\sum_{i\in S}u_i^2,\qquad H=\sum_{i\in S}u_i^3 .
\]
Choose two independent vectors $\sigma,\zeta$ with independent uniform signs in $S$ and zero elsewhere. Put $\theta_i=\sigma_i\zeta_i$. With $X=u\cdot\sigma$, $Y=u\cdot\zeta$, $Z=u\cdot\theta$ we have
\[
 \E XYZ=H,\quad \E X^2=W^2-b^2,\quad \E X^4\le3W^4,\quad
                                      \E (XYZ)^2\le15W^6 .
\]
Indeed $\E\sigma_i\zeta_j\theta_l$ on $S$ is one only for $i=j=l$ and zero otherwise. For the fourth and sixth moments of each sign sum, even multiplicities are necessary and pairing the indices gives at most $3W^4$ and $15W^6$, respectively. Apply H\"older with three equal exponents for the last inequality.

Let $n_0=2^{18}$ and generate independent triples $(\sigma_r,\zeta_r,\theta_r)$ as above for $1\le r\le n_0$. Define
\[
 \widehat H=\frac1{n_0}\sum_{r=1}^{n_0}
  A_*(\sigma_r)A_*(\zeta_r)A_*(\theta_r),\qquad
 \widehat V=b^2+\frac1{n_0}\sum_{r=1}^{n_0}A_*(\sigma_r)^2 .
\]
Return $B=\one_{\{\widehat H<-\widehat V^{3/2}/8\}}$. With exact sums $u\cdot v$ the chance of errors exceeding $W^3/32$ or $W^2/8$ is at most $(15\cdot32^2+3\cdot8^2)/2^{18}<1/10$ by the variance bound. Each perturbed factor is bounded by $2\sqrt d$, so replacing factors one by one changes a product by at most $12d\Delta\le W^3/32$ and a square by at most $4\sqrt d\Delta\le W^2/8$. Thus with probability at least $9/10$,
\[
                  |\widehat H-H|\le W^3/16,\qquad
                  |\widehat V-W^2|\le W^2/4 .
\]
On a good subset, $\sum_{j\in S\setminus\{i\}} |u_j|^3\le(\sum_{j\in S\setminus\{i\}}u_j^2)^{3/2}\le |u_i|^3/64$. Thus $H\le-(1-1/64)|u_i|^3\le-W^3/4$ since $W^2\le(33/16)u_i^2$. If $\min_{i\in S}u_i\ge-W/64$, then $H\ge-(W/64)\sum_{i\in S}u_i^2\ge-W^3/64$. Hence for a retained candidate the bit mean $\lambda=\E[B\mid S,x,h]$ satisfies
\begin{equation}\label{gap}
 \text{good}\ \Rightarrow\ \lambda\ge9/10,\qquad
       \min_{i\in S}u_i\ge-W/64\ \Rightarrow\ \lambda\le1/10 ,
\end{equation}
using $3/16>(5/4)^{3/2}/8$ and $5/64<(3/4)^{3/2}/8$.

\paragraph{Selection.}
Pair the $m$ candidates in a fixed order. In round $j=1,\ldots,\log_2m$ use $\ceil{20j^2/\eta_j^2}$ fresh bits per remaining candidate, where $\eta_j=1/(16j^2)$. Advance the larger empirical mean in each pair, breaking ties by list order. In the analysis, if there is a retained good candidate, fix the first in list order before generating any signs. Track the winner of its match and then the successive winners on that path. Conditional on all candidates and the past, the two estimates in this match each have variance at most $1/(4\ceil{20j^2/\eta_j^2})$. Writing $n_j=\ceil{20j^2/\eta_j^2}$, the probability that either empirical mean misses by more than $\eta_j$ is at most $2/(4n_j\eta_j^2)\le1/(40j^2)$. Otherwise the true mean decreases by at most $2\eta_j$. Since $\sum_{j\ge1} j^{-2}\le2$, except with probability $1/20$ the winner has mean at least $9/10-1/4>1/2$. By \eqref{gap} it is retained and has some $u_i<-W/64$. The total number of bits is $O(m\sum_{j\ge1}j^6/2^j)=O(m)$.

\paragraph{Recovery.}
For a retained winner take the smallest odd integer $l\ge\log_2(40d)$. Use $l$ independent batches, each with $2^{20}$ fresh sign vectors on the winning subset. Form
\[
 T_{i,j}=2^{-20}\sum_{r=1}^{2^{20}}\sigma_{j,r,i}A_*(\sigma_{j,r}),\qquad
 \widehat u_i=\operatorname{median}_{1\le j\le l}T_{i,j}
 \quad(i\in S),
\]
using the same observations for every $i$. Conditional on the winner and the past, the exact summands $\sigma_i(u\cdot\sigma)$ have mean $u_i$ and variance $\sum_{r\in S\setminus\{i\}}u_r^2\le W^2$. The error due to \eqref{err} in each average is at most $\Delta$. Thus a batch misses $u_i$ by more than $W/256+\Delta<W/192$ with probability at most $256^2/2^{20}=1/16$. The probability of any median error exceeding $W/192$ is at most $d2^l(1/16)^{l/2}\le1/40$ by a union bound over coordinates and possible sets of failing batches. Choose $i$ minimizing $\widehat u_i$, breaking ties by index. On the successful events $u_i<-W/64+2W/192=-W/192$. Reject only on observing $f(x)>f(x+he_i)$ at that coordinate. Accept for a discarded winner.

\paragraph{Implementation and total cost.}
The actual tester uses $A(v)$ in place of $A_*(v)$ throughout and makes the final value comparison. For the analysis alone put
\[
 A_*(v)=\max\{u\cdot v-\Delta,\ \min(A(v),u\cdot v+\Delta)\}.
\]
Conditional on the candidates these functions are fixed before sampling any signs. Generate sign tables in advance, independently for every candidate and every possible round, including recovery at every possible winner. Include every $e_i$ as well. An upper bound on the total number of table entries is
\[
 P_*=m\left(d+2^{20}l+3\cdot2^{18}
                    \sum_{j=1}^{\log_2 m}\ceil{20j^2/\eta_j^2}\right).
\]
Compute $a,t_0,Z_*,q_0,h_0,b,\Delta,m,l,P_*$ from the parameters, then set $N=\ceil{2560\,d^2P_*/\Delta^2}$ before drawing any candidates. For each candidate generate the potential directions from its subset and the sign tables even if it will be discarded. Each such direction is independent of that candidate's $x,h$. Conditioning only on the direction, \eqref{fourier} gives
\[
 \PP\{x\in Q_h,\ |A(v)-v\cdot\nabla g_h(x)|>\Delta\mid v\}
 \le\frac1{N\Delta^2}\sum_{j=0}^{N-1}\int_{Q_{h_j}}
     |A(v)-v\cdot\nabla g_{h_j}(x)|^2\dd x
 \le\frac{64d^2}{N\Delta^2},
\]
using step $h_j$ in the $j$th term. A union bound over the entire table gives probability at most $1/40$ of any alteration at a retained candidate. Otherwise the actual and auxiliary runs agree at each visited entry, so their choices coincide. Since $e_i$ was included, $u_i<-W/192$ and $\Delta<W/192$ imply $A(e_i)<0$. We have bounded the failure probabilities for the auxiliary run without conditioning on the table accuracy event. The four failure probabilities on a far input sum to at most $1/40+1/20+1/40+1/40=1/8$. On a monotone input the final comparison can never give a rejection.

Only the visited entries cost queries. Each uses at most two values, for a total of $O(m+\log(2d))$ queries. If $s=2$, $Z_*=1+\floor{\log_2d}$ and $m=O(a^{-2}\log(2d))$. This gives the upper bounds of Theorems~\ref{main} and \ref{joint}. For fixed $\tau<c_p$ choose $\tau_0\in(\tau,c_p)$. Then $\tau^{-2}(1+\log(\tau\sqrt d))\asymp_\tau\log(2d)$ for large $d$, giving Theorem~\ref{main} by Proposition~\ref{affine}. Propositions~\ref{affine} and \ref{tiny} give the two lower bounds of Theorem~\ref{joint}. For $1\le s=p<2$ the weights beyond $k=dt_0^2$ form a decreasing geometric progression of ratio $2^{-(2-p)/2}$, so
\[
 Z_*\asymp_p 1+\log(dt_0^2),\qquad
 m\asymp_p \frac{1+\log(dt_0^2)}{a^p t_0^{2-p}} .
\]
With $a=1/(2R)$ the formula for $m$ has the two orders in \eqref{jrate}, also for $\sqrt d/2\le R\le\sqrt d$ where both are comparable to $d$. These bounds absorb $\log(2d)$ since $R^2(1+\log(\sqrt d/R))$ is increasing on $[1,\sqrt d]$. In the second regime $R\le\exp(Ad)$ implies $(R/\sqrt d)^{p^2/(d+p)}\le\exp(Ap^2)$. This proves Corollary~\ref{jointcor}.

The step may be exponentially small in $N$. No claim about finite-precision or noisy answers is made. All lower bounds used exact real measurements and therefore place no restriction on the precision used by the tester.

\paragraph{An exact rate for the linear subclass.}
Let $\cQ_p^{\mathrm{lin}}$ denote the query complexity restricted to $f_w(x)=w\cdot x$, $|w|\le1$. For every fixed $1\le p<\infty$ and $0<\tau_0<c_p$, the same arguments give, uniformly in $R\ge1/\tau_0$ for large $d$,
\begin{equation}\label{linrate}
 \cQ_p^{\mathrm{lin}}(d,1/R)\asymp_{p,\tau_0}
 \begin{cases}
 R^2(1+\log(\sqrt d/R)),&R\le\sqrt d,\\
 d,& R\ge\sqrt d.
 \end{cases}
\end{equation}
Indeed the lower bounds are Proposition~\ref{affine}. For the upper bound put $r=|w^-|$. If $r>0$ the variable $T=\sum_i w_i^-U_i/r$ from \eqref{linear-eq} satisfies $\E\exp(tT)\le\exp(t^2/8)$, since each factor is bounded by $\cosh(tw_i^-/(2r))\le\exp(t^2(w_i^-)^2/(8r^2))$ by symmetry and the power series. Thus $\PP(|T|\ge u)\le2\exp(-2u^2)$ for $u>0$ by using $t=\pm4u$. Consequently $d_p(f_w)\le D_p r$ where
\[
 D_p=1+2c_p+\left(2p\int_0^\infty u^{p-1}\exp(-2u^2)\dd u\right)^{1/p}.
\]
This holds also for $r=0$. Use the subset rule with $s=1$, $a=\tau/D_p$ and $u=w$. On a far input $r\ge a$. All signed sums $w\cdot v$ are exact differences $f_w(v^+)-f_w(v^-)$ for the ternary directions used above, where $v_i^\pm=\max(\pm v_i,0)$. There is no boundary or smoothing error. Run selection and recovery and verify $f_w(e_i)<f_w(0)$ before rejecting. For $R\le\sqrt d$ the preceding calculation of $m$ gives the first rate in \eqref{linrate}, with $m=O_p(d)$ when $\sqrt d/D_p\le R\le\sqrt d$. For $R\ge\sqrt d$ read $w_i=f_w(e_i)$ for every $i$ and check signs. This result, like Theorem~\ref{main}, is independent of \eqref{directed}.

\paragraph{Provenance.}
The signed-difference tester and grid argument are adapted from the companion manuscript \cite{Light}. The present paper develops the lower bounds in Sections~\ref{info}--\ref{small} and uses the reweighted sampling rule of Section~\ref{subsize} for the two-parameter result. OpenAI ChatGPT developed and checked the arguments and generated most of the text. A human has checked and understood parts of the work. The proofs have not been formally verified.

\end{document}